\documentclass{amsart}
\usepackage[left=2cm, right=2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsfonts, amsthm, amssymb, mathtools, etoolbox}

\usepackage{tikz, tikz-cd}
\usepackage{xcolor, array}
\usepackage[colorlinks=true, urlcolor=blue, linkcolor=blue, citecolor=blue]{hyperref}
\usepackage{cleveref}
\usepackage{bookmark}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[subsection]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\crefname{claim}{Claim}{Claims}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{mainthm}{Theorem}

\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\Alt}{\mathfrak A}
\newcommand{\PP}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\RR}[1]{\mathrm{R}(#1)}
\newcommand{\WW}{\mathrm{W}}
\newcommand{\esik}{\'Esik}
\DeclareMathOperator{\Stab}{Stab}
\usetikzlibrary{arrows.meta,automata,positioning}
\definecolor{edgeX}{RGB}{18,72,140}
\definecolor{edgeY}{RGB}{156,57,16}
\hypersetup{pdftitle={A counterexample to Conway's letter reduction conjecture},
  pdfauthor={Ryuya Hora},pdfsubject={Regular languages and equational logic}}

\title[Conway's letter reduction conjecture]{A counterexample to Conway's letter reduction conjecture}
\author{Ryuya Hora}
\address{ZEN University, Tokyo, Japan}
\email{ryuya\_hora@zen.ac.jp}
\date{December 29, 2026}
\subjclass[2020]{Primary 68Q70. Secondary 68Q45, 16Y60, 08B05}
\keywords{Regular expression, rational identity, Conway semiring, permutation automaton, alternating group, Lean}
\thanks{This work was supported by JSPS KAKENHI Grant Number JP26K24500.}
\thanks{This article was primarily generated by AI. The human contribution is described at the end of the main text.}

\begin{document}
\begin{abstract}
For each $n\ge2$, the cycle $(1\,2\,\ldots\,n)$ and the transposition $(1\,2)$ give a two-letter identity of regular languages.
Conway asked whether these identities, together with the classical axioms, suffice to derive every regular identity.
We give a negative answer.
We adjoin one element to the power set of the alternating group on five letters and change the star of every subset that generates the whole group.
The sign of the action on cosets shows that the proposed two-letter identities all hold in this semiring.
A regular identity obtained from two $3$-cycles fails.
Over the same semiring the five-state identity already fails for two-by-two matrices.
We give a formal proof in Lean.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Two ways of cutting a word}
Take any word in $x$ and $y$.
Starting at the marked point in either graph of Figure~\ref{fig:two},
read the word from left to right.
Cut it each time we come back to the starting point.
We get a sequence of first returns, followed by a word which may be empty and in which we never return.
Thus each graph gives an identity of the form
\[
                    (x+y)^*=B^*T,
\]
where $B$ describes the first returns and $T$ describes the possible tails.
How much does it matter which permutations we use to obtain such identities?

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  point/.style={circle,draw,minimum size=5.3mm,inner sep=0pt,fill=white,font=\small},
  ex/.style={-{Stealth[length=1.7mm]},draw=edgeX,text=edgeX,semithick},
  ey/.style={-{Stealth[length=1.7mm]},draw=edgeY,text=edgeY,semithick},
  startarrow/.style={-{Stealth[length=1.8mm]},semithick},
  every loop/.style={looseness=5.8,min distance=6.7mm},
  every node/.style={font=\small}]
\begin{scope}
  \node[point] (a1) at (-1.12,.95) {$1$};
  \node[point] (a2) at (1.12,.95) {$2$};
  \node[point] (a3) at (1.79,-.55) {$3$};
  \node[point] (a4) at (0,-1.36) {$4$};
  \node[point] (a5) at (-1.79,-.55) {$5$};
  \draw[startarrow] (-2.34,.95) -- (a1);
  \path[ex] (a1) edge[bend left=20] node[above] {$x$} (a2)
    (a2) edge node[right] {$x$} (a3) (a3) edge node[above] {$x$} (a4)
    (a4) edge node[above] {$x$} (a5) (a5) edge node[left] {$x$} (a1);
  \path[ey] (a1) edge[bend right=13] node[above] {$y$} (a2)
    (a2) edge[bend left=42] node[below] {$y$} (a1)
    (a3) edge[loop right] node[right] {$y$} (a3)
    (a4) edge[loop below] node[below] {$y$} (a4)
    (a5) edge[loop left] node[left] {$y$} (a5);
  \node at (0,-2.95) {$(1\,2\,3\,4\,5)$ and $(1\,2)$};
\end{scope}
\begin{scope}[xshift=7.4cm]
  \node[point] (b3) at (0,-.28) {$3$};
  \node[point] (b1) at (-1.83,.85) {$1$};
  \node[point] (b2) at (-1.83,-1.41) {$2$};
  \node[point] (b4) at (1.83,.85) {$4$};
  \node[point] (b5) at (1.83,-1.41) {$5$};
  \draw[startarrow] (0,1.06) -- (b3);
  \path[ex] (b3) edge node[above] {$x$} (b1)
    (b1) edge node[right] {$x$} (b2)
    (b2) edge node[below] {$x$} (b3)
    (b4) edge[loop right] node[right] {$x$} (b4)
    (b5) edge[loop right] node[right] {$x$} (b5);
  \path[ey] (b3) edge node[above] {$y$} (b4)
    (b4) edge node[left] {$y$} (b5)
    (b5) edge node[below] {$y$} (b3)
    (b1) edge[loop left] node[left] {$y$} (b1)
    (b2) edge[loop left] node[left] {$y$} (b2);
  \node at (0,-2.95) {$(1\,2\,3)$ and $(3\,4\,5)$};
\end{scope}
\end{tikzpicture}
\caption{Two automata on five points. The unlabelled arrow marks the start.
Every point is accepting. The first automaton gives $\RR5$.
The second gives $\WW$. We shall separate these identities in a finite semiring.}
\label{fig:two}
\end{figure}

For the left graph, both letters take us from $1$ to $2$.
There we can return at once by $y$, or go around the cycle by $x$,
waiting any number of steps by $y$ at each of $3,4,5$.
For the analogous graph on $n$ points, put
\begin{align*}
 B_n(x,y)&=(x+y)\bigl(y+(xy^*)^{n-2}x\bigr),\\
 T_n(x,y)&=1+(x+y)\sum_{i=0}^{n-2}(xy^*)^i .
\end{align*}
The resulting identities are
\begin{equation}\label{eq:R}
 (x+y)^*=B_n(x,y)^*T_n(x,y) \qquad (n\ge 2).
 \tag{$\RR n$}
\end{equation}
For $n=2$ both letters interchange the two points, so each first return has length two.

In the right graph, a first return starting with $x$ has precisely three $x$'s,
with any number of $y$'s between consecutive $x$'s.
A first return starting with $y$ has the same description with the letters interchanged.
Put $u=xy^*$ and $v=yx^*$.
We get
\begin{equation}\label{eq:W}
 (x+y)^*=(u^2x+v^2y)^*(1+u+u^2+v+v^2).
 \tag{$\WW$}
\end{equation}
Indeed, a nonempty tail beginning with $x$ belongs to $u$ or $u^2$,
and one beginning with $y$ belongs to $v$ or $v^2$.
The decomposition proves inclusion from left to right in both identities.
The reverse inclusion follows since every factor is a language over $\{x,y\}$.

\subsection{The question and the answer}
In a regular expression, $0$ is the empty language and $1=\{\eps\}$, where $\eps$ is the empty word.
Addition is union, multiplication is concatenation, and $L^*$ is the union of $L^j$ over $j\ge0$.
An identity is \emph{regular} if it holds under every substitution of regular languages for its variables.
The two identities above hold even for arbitrary languages.
In fact, replacing a word by the product of the languages assigned to its letters
and taking the union over the words preserves the two constants, the two binary operations and star.

Consider the equations of a semiring with idempotent addition.
Multiplication need not be commutative.
We also impose the three equations
\begin{align}
 1^*&=1, \tag{I}\label{eq:I}\\
 (xy)^*&=1+x(yx)^*y, \tag{M}\label{eq:M}\\
 (x+y)^*&=x^*(yx^*)^*. \tag{S}\label{eq:S}
\end{align}
The question is whether adding all of~\eqref{eq:R} gives a complete equational system for regular identities.
Here we allow the rules of equational logic, including arbitrary simultaneous substitution of expressions for variables.

\begin{mainthm}\label{thm:main}
The regular identity~\eqref{eq:W} cannot be derived from the idempotent semiring equations,
\eqref{eq:I}, \eqref{eq:M}, \eqref{eq:S} and all the identities~\eqref{eq:R}.
This remains true if we also allow
\begin{equation}\label{eq:extra}
 (x+y)^*=(x^*y)^*x^*,\qquad
 (x^*)^*=x^*,\qquad
 x^*=(x^m)^*\sum_{j=0}^{m-1}x^j \quad(m\ge2).
\end{equation}
A single semiring with $2^{60}+1$ elements witnesses the failure.
\end{mainthm}

Conway proposed several systems of equations in~\cite{Conway}.
Krob proved completeness for group identities, even when one restricts to symmetric groups~\cite{Krob,KrobShort}.
In the group identity one has a separate variable for each element of the group.
The $n$-cycle and the transposition $(1\,2)$ generate the whole symmetric group, since conjugating the transposition by powers of the cycle gives all the adjacent transpositions.
Can one also economize on the letters, using the two-letter identities~\eqref{eq:R}?
This is Conway's letter reduction conjecture in the terminology of \esik{}~\cite[Introduction and \S5.1]{Esik01}.
We use the explicit formulation in Lagarias~\cite[\S3, equation $\RR n$]{Lagarias}
and Sin'ya~\cite[Part V]{Sinya}.
The extra equations in~\eqref{eq:extra} cover the classical axioms in Lagarias's formulation.
Theorem~\ref{thm:main} concerns the specific family~\eqref{eq:R} and makes no assertion about other families of two-variable identities.

Here is the idea of the proof.
Suppose that the two letters, now interpreted as subsets of a finite group $G$, together generate $G$.
Do the products belonging to first returns still generate $G$?
For the left graph and all its $n$-point analogues, the answer is yes if $G$ is perfect.
Otherwise the transposition in the picture would give a sign character on $G$,
or there would be a nontrivial cyclic quotient.
For the right graph, take $G=\Alt_5$ and use the two $3$-cycles themselves.
Every first return fixes $3$.
We shall make the star operation detect this difference.

Section~\ref{sec:star} gives the semiring, Section~\ref{sec:sign} proves the assertion about first returns,
and Section~\ref{sec:five} completes the proof.
Section~\ref{sec:mat} explains why the corresponding completeness result for iteration categories
does not settle the scalar question.
Appendix~\ref{sec:lean} describes the formalization.

\section{Changing the star on the power set of a group}\label{sec:star}

\subsection{Two values for the whole group}
Let $G$ be a nontrivial finite group with identity $e$.
For $X,Y\subseteq G$ write
\[
 X+Y=X\cup Y,\qquad XY=\{xy\mid x\in X,\ y\in Y\},\qquad
 0=\varnothing,\qquad 1=\{e\}.
\]
The ordinary star will be denoted by
\[
 X^\circ=\bigcup_{j\ge0}X^j=\gen{X}.
\]
The last equality holds because the inverse of each element of a finite group is a nonnegative power of that element.
The interpretation of languages by unions of products used in Section~\ref{sec:intro} works just as well with letters valued in $\PP(G)$.
In particular, both~\eqref{eq:R} and~\eqref{eq:W} hold for the operation $X\mapsto X^\circ$.

Adjoin one new element $\Omega$ and put
\[
 S(G)=\PP(G)\sqcup\{\Omega\}.
\]
Set $z+\Omega=\Omega+z=\Omega$ for all $z$,
and set $z\Omega=\Omega z=\Omega$ for $z\ne0$ and $0\Omega=\Omega0=0$.
This gives an idempotent semiring.
Indeed, a product is zero if it has a zero factor.
If no factor is zero and some factor is $\Omega$, the product is $\Omega$,
since a product of nonempty sets is nonempty.
This proves associativity in the new cases.
For distributivity, multiplication by $\Omega$ preserves sums since a sum vanishes precisely when both summands vanish.
If a summand is $\Omega$, multiplication on either side by any nonzero element gives $\Omega$ on both sides of the distributive law.

Define the new star by
\begin{equation}\label{eq:newstar}
 X^*=
 \begin{cases}
 X^\circ &\text{if }X^\circ\ne G,\\
 \Omega &\text{if }X^\circ=G,
 \end{cases}
 \qquad \Omega^*=\Omega .
\end{equation}
In particular $G$ and $G^*=\Omega$ are distinct elements.
We use the order given by inclusion on $\PP(G)$ with $\Omega$ above every subset.
All the operations are increasing in each argument, and $X^\circ\le X^*$.
Every subset of a proper subgroup has the same star as before.
In fact, for any proper subgroup $H<G$, all operations on $\PP(H)$ are unchanged.

\subsection{The product and sum equations}

\begin{lemma}\label{lem:basic}
For every nontrivial finite group $G$, the semiring $S(G)$ satisfies
\eqref{eq:I}, \eqref{eq:M} and~\eqref{eq:S}.
\end{lemma}

\begin{proof}
Since $\{e\}$ is a proper subgroup, $1^*=1$.
With ordinary star we have
\begin{equation}\label{eq:ordinary}
 (XY)^\circ=1+X(YX)^\circ Y,\qquad
 (X+Y)^\circ=X^\circ(YX^\circ)^\circ .
\end{equation}
For the first equality, remove the first and last factors from a nonempty alternating product.
For the second, cut a product of elements of $X$ and $Y$ just before each factor chosen from $Y$.

For~\eqref{eq:M}, suppose $X,Y$ are nonempty.
If $(XY)^\circ=G$, then
\[
 G=YGX=Y(XY)^\circ X\subseteq(YX)^\circ .
\]
Interchanging $X$ and $Y$ gives the converse.
Thus either both stars in the first equality of~\eqref{eq:ordinary} stay unchanged, or both become $\Omega$.
In the latter case $X\Omega Y=\Omega$.
If either input is zero, both sides of~\eqref{eq:M} are $1$.
If either input is $\Omega$ and the other is nonzero, both sides are $\Omega$.

For~\eqref{eq:S}, the only case for subsets that needs attention is $(X+Y)^\circ=G$.
Otherwise we can work in the power set of a proper subgroup.
If $X^\circ=G$, then $X^*=\Omega$ and the other factor on the right is at least $1$.
If $X^\circ\ne G$, then $Y$ is nonempty and
\[
 G=Y(X+Y)^\circ=YX^\circ(YX^\circ)^\circ\subseteq (YX^\circ)^\circ .
\]
Now $X^*=X^\circ$ and $(YX^*)^*=\Omega$.
In both cases the right-hand side is $\Omega$, as required.
Finally, if an input is $\Omega$, both sides of~\eqref{eq:S} are $\Omega$, since every star is nonzero.
\end{proof}

\section{The sign of the action on the cosets}\label{sec:sign}

\subsection{The first returns generate the group}
A group is \emph{perfect} if every homomorphism from it to an abelian group is trivial.
For subsets $X,Y$ we first evaluate the expression for $B_n$ using ordinary star.
Put
\[
 \widehat B_n(X,Y)=(X\cup Y)\bigl(Y\cup (XY^\circ)^{n-2}X\bigr).
\]

\begin{lemma}\label{lem:coset}
Let $G$ be a nontrivial finite perfect group and let $X,Y\subseteq G$ satisfy $\gen{X\cup Y}=G$.
For every $n\ge2$,
\[
                    \gen{\widehat B_n(X,Y)}=G .
\]
\end{lemma}

\begin{proof}
Write $B=\widehat B_n(X,Y)$ and $K=\gen{B}$.
If $X=\varnothing$, then $B=Y^2=\widehat B_2(Y,\varnothing)$ and $Y$ is nonempty.
It therefore suffices to treat $X\ne\varnothing$.

Fix $x\in X$.
Let $G$ act by left multiplication on the set $G/K$ of left cosets.
We do not assume that $K$ is normal.
Put
\[
 q_i=x^iK\qquad(0\le i\le n).
\]
Since $X^n\subseteq B$, we have $q_n=q_0$.
There may be other coincidences among these cosets.

We claim that each $s\in X$ acts on this list by
\begin{equation}\label{eq:cycle}
                     s q_i=q_{i+1}\qquad (0\le i\le n-1).
\end{equation}
Indeed $x^{n-1-i}s x^i$ and $x^n$ belong to $X^n\subseteq K$.
Their left cosets coincide, and we can cancel the common left factor $x^{n-1-i}$.

For each $y\in Y$ we claim that
\begin{equation}\label{eq:swap}
 yq_0=q_{n-1},\qquad yq_{n-1}=q_0,\qquad
 yq_i=q_i\quad(1\le i\le n-2).
\end{equation}
To see the first equality, cancel $x$ from $xyK=x^nK$.
For the second, use $yx^{n-1}\in B$.
For the last one, we have
\[
 x^{n-i}yx^i
 = x\,\bigl(x^{n-i-2}(xy)x^{i-1}\bigr)x\in X(XY^\circ)^{n-2}X
 \subseteq B .
\]
The middle product has $n-2$ factors in $XY^\circ$.
Cancel $x^{n-i}$ from $x^{n-i}yx^iK=x^nK$.
When $n=2$ there is no middle index to consider.

By~\eqref{eq:cycle} and~\eqref{eq:swap}, the set $\{q_0,\ldots,q_{n-1}\}$ is closed under the action of $X\cup Y$.
Every element of $G$ is a product of elements of $X\cup Y$, so this set contains the orbit of $q_0$.
It is therefore all of $G/K$.

Suppose $Y$ is nonempty and take $y\in Y$.
If $q_0\ne q_{n-1}$, then $y$ interchanges these two cosets and fixes every other coset.
Thus the composite
\[
              G\longrightarrow \Sym(G/K)
              \xrightarrow{\ \mathrm{sgn}\ }\{1,-1\}
\]
takes $y$ to $-1$, contrary to perfectness.
So $q_0=q_{n-1}$.
Applying $x$ gives $q_1=q_n=q_0$, and all the $q_i$ coincide.

If $Y$ is empty, all elements of the generating set $X$ induce the same permutation by~\eqref{eq:cycle}.
The image of the action is cyclic and hence trivial, again by perfectness.
In both cases $G/K$ has one element, so $K=G$.
\end{proof}

\subsection{All values of the parameter}

\begin{proposition}\label{prop:all}
If $G$ is a nontrivial finite perfect group, $S(G)$ satisfies~\eqref{eq:R}
for every $n\ge2$, as well as~\eqref{eq:extra}.
\end{proposition}

\begin{proof}
First take $X,Y\subseteq G$.
If they generate a proper subgroup, all calculations take place in its power set and we have the ordinary language identity.
Otherwise Lemma~\ref{lem:coset} gives
\[
 \Omega=\bigl(\widehat B_n(X,Y)\bigr)^*\le B_n(X,Y)^*.
\]
The inequality follows from $Y^\circ\le Y^*$.
Since $T_n(X,Y)\ge1$, we get $B_n(X,Y)^*T_n(X,Y)=\Omega=(X+Y)^*$.
If an input is $\Omega$, the summand for $i=0$ gives $T_n(X,Y)=\Omega$.
Its left factor is nonzero and both sides are again $\Omega$.

For the first equation of~\eqref{eq:extra}, use $(ab)^*a=a(ba)^*$.
Indeed~\eqref{eq:M} gives $(ab)^*a=a+a(ba)^*ba$, and $(ba)^*=1+(ba)^*ba$ follows by taking the first factor in~\eqref{eq:M} to be $1$.
Now take $a=x^*$ and $b=y$ and apply~\eqref{eq:S}.
The second equation follows from~\eqref{eq:newstar}, since each star is either a proper subgroup or $\Omega$.
For the third equation put $y=0$ in~\eqref{eq:R} and take $n=m$.
\end{proof}

\section{Two cycles with one common point}\label{sec:five}

\subsection{The group}
From now on we compose permutations as functions, so the rightmost factor acts first.
Put
\[
 a=(1\,2\,3),\qquad b=(3\,4\,5),\qquad G=\gen{a,b}.
\]
We record elementary proofs of the two properties of $G$ we need.

\begin{lemma}\label{lem:five}
The group $G$ is perfect and equals the alternating group $\Alt_5$.
\end{lemma}
\begin{proof}
We have $a^3=b^3=e$, and $ab$ and $ab^{-1}$ are both $5$-cycles.
In an abelian image of $G$, the images of $ab$ and $ab^{-1}$ therefore
have order dividing both $3$ and $5$.
Both are trivial.
Thus $a$ and $b$ have the same image, whose square and cube are both trivial.
This proves perfectness.

The element $ab$ acts transitively on the five points.
The stabilizer of $1$ contains $b$ and $a^{-1}ba=(2\,4\,5)$, which together act transitively on the other four points.
The pointwise stabilizer of $1,2$ contains $b$, of order three.
Hence $|G|\ge5\cdot4\cdot3=60$.
Since $a,b$ are even, $G\subseteq\Alt_5$, giving equality.
\end{proof}

\subsection{Evaluating the two sides}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:basic} and~\ref{lem:five} and Proposition~\ref{prop:all},
$S(G)$ satisfies all the stated axioms.
Substitute $X=\{a\}$ and $Y=\{b\}$ into~\eqref{eq:W}.
The left-hand side is $\Omega$, since $a,b$ generate $G$.

Both $X^*$ and $Y^*$ are ordinary cyclic subgroups of order three.
Hence the argument of the outer star on the right is the set
\[
 L=\{ab^iab^ja\mid i,j\ge0\}\cup\{ba^iba^jb\mid i,j\ge0\}.
\]
Every element of $L$ fixes $3$.
Indeed, reading the first product from the right, the three occurrences of $a$ take $3$ to $1$, then to $2$, then back to $3$.
The intervening powers of $b$ fix $1$ and $2$.
In the second product the three occurrences of $b$ take $3$ through $4$ and $5$ back to $3$, and $a$ fixes $4$ and $5$.
This checks the order of multiplication directly, even though we read words from the left in Figure~\ref{fig:two}.

It follows that $\gen L\le\Stab_G(3)<G$, since $a$ moves $3$.
Thus every star on the right of~\eqref{eq:W} has its ordinary value.
By the word decomposition, this right-hand side is exactly $(X+Y)^\circ=G$.
We have obtained the two distinct values $\Omega$ and $G$ in a semiring of cardinality $2^{60}+1$.
Every rule of equational logic preserves validity in a given algebra.
In particular, substitution amounts to evaluating the substituted expressions first.
Thus~\eqref{eq:W} cannot be derived.
\end{proof}

\begin{remark}
The star in~\eqref{eq:newstar} need not give the least solution of a fixed point equation.
For the same $X,Y$, we have $1+(X+Y)G=G$ whereas $(X+Y)^*=\Omega>G$.
The distinction matters when one allows a star induction rule in addition to equations.
\end{remark}

\section{What happens on pairs of states?}\label{sec:mat}

\subsection{Scalar and matrix substitutions}
There is a closely related positive result.
In iteration categories, the Conway identities together with the identities for the cycle and transposition automata form a complete system~\cite[Theorem 4.5]{Esik99}.
In fact any infinite subfamily of the latter identities suffices~\cite[equation (17) and the following paragraph]{Esik17}.
In this statement the identities are required at every object.
For example, the proof of~\cite[Lemma 4.1]{Esik17} applies an automaton identity at $A^2$.
To see where the size of the object enters, consider the linear map
$(z,w,c)\mapsto xz+yw+c$.
Let the unknowns and the parameter $c$ be columns of a common size, and let $x,y$ be square matrices of that size.
The system for the cycle and transposition automaton with $n\ge3$ is
\begin{align*}
 z_1&=(x+y)z_2+c,\\
 z_2&=xz_3+yz_1+c,\\
 z_i&=xz_{i+1}+yz_i+c\qquad(3\le i\le n),\qquad z_{n+1}=z_1 .
\end{align*}
At each elimination we use $z=a^*b$ for $z=az+b$.
Starting at $i=n$ and going down to $3$, we substitute $z_i=y^*(xz_{i+1}+c)$.
Thus
\[
 z_2=\bigl(y+(xy^*)^{n-2}x\bigr)z_1+\sum_{j=0}^{n-2}(xy^*)^jc .
\]
This leaves $z_1=B_n(x,y)z_1+T_n(x,y)c$.
The selected value of $z_1$ is $B_n(x,y)^*T_n(x,y)c$.
Identifying all the states at the outset gives $(x+y)^*c$.
Equality for every column $c$ is precisely~\eqref{eq:R}, as we see by taking unit columns.
On passing from one coordinate to a pair, the coefficients become two-by-two matrices.
Does the validity of all the scalar equations already imply the same equations for these coefficients?

For any two-by-two matrix $C$ over $S(G)$ we use the following matrix star, obtained by eliminating the second variable first.
\begin{equation}\label{eq:matrix}
 C=\begin{pmatrix}h&k\\ \ell&m\end{pmatrix},\qquad
 v=m^*,\quad u=(h+kv\ell)^*,\qquad
 C^*=\begin{pmatrix}u&ukv\\ v\ell u&v+v\ell ukv\end{pmatrix}.
\end{equation}
Indeed, in the equations $z_1=hz_1+kz_2+c_1$ and $z_2=\ell z_1+mz_2+c_2$,
put $z_2=v(\ell z_1+c_2)$ and then $z_1=u(c_1+kvc_2)$.
The coefficients of $c_1,c_2$ give~\eqref{eq:matrix}.

\begin{mainthm}\label{thm:matrix}
The semiring $S(\Alt_5)$ satisfies every scalar identity~\eqref{eq:R},
but its two-by-two matrices with star~\eqref{eq:matrix} fail $\RR5$.
\end{mainthm}

\subsection{Two $5$-cycles and a switch}
Put
\[
 r=ab=(1\,2\,3\,4\,5),\qquad d=ar=(2\,1\,3\,4\,5),\qquad
 A=\begin{pmatrix}\{r\}&0\\0&\{d\}\end{pmatrix},
 \qquad B=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Here $1=\{e\}$.
The cycles agree along $3\mapsto4\mapsto5$. On pairs, the switch $B$ recovers the transposition in the left graph of Figure~\ref{fig:two}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  vtx/.style={draw,rounded corners=2pt,minimum height=6.5mm,inner xsep=5pt},
  a/.style={-{Stealth[length=1.8mm]},semithick,draw=edgeX,text=edgeX},
  b/.style={-{Stealth[length=1.8mm]},semithick,draw=edgeY,text=edgeY},
  every loop/.style={looseness=5,min distance=6.8mm}]
  \node[vtx] (p) at (0,0) {$(2,1)$};
  \node[vtx] (t) at (2.6,0) {$(3,3)$};
  \node[vtx] (u) at (5.2,0) {$(4,4)$};
  \node[vtx] (v) at (7.8,0) {$(5,5)$};
  \node[vtx] (q) at (10.4,0) {$(1,2)$};
  \path[a] (p) edge node[above] {$A$} (t) (t) edge node[above] {$A$} (u)
    (u) edge node[above] {$A$} (v) (v) edge node[above] {$A$} (q);
  \draw[a] (q.north) -- ++(0,1.34) -| node[pos=.25,above] {$A$} (p.north);
  \draw[b,{Stealth[length=1.8mm]}-{Stealth[length=1.8mm]}] (p.south) -- ++(0,-.90) -| node[pos=.25,below] {$B$} (q.south);
  \path[b] (t) edge[loop above] node[right=1pt] {$B$} (t)
    (u) edge[loop above] node[right=1pt] {$B$} (u)
    (v) edge[loop above] node[right=1pt] {$B$} (v);
\end{tikzpicture}
\caption{On the five indicated pairs $A$ gives a cycle, while $B$ exchanges the endpoints and fixes the three equal-coordinate pairs. In a product of matrices we follow arrows from the rightmost factor first.}
\label{fig:pairs}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
Scalar validity is Proposition~\ref{prop:all}.
The upper left entry of $(A+B)^*$ is $(\{r\}+\{d\}^*)^*$.
Since $dr^{-1}=a$ and $a^{-1}r=b$, the two permutations $r,d$ generate $G=\Alt_5$.
This entry is therefore $\Omega$.

To control the other side, write $P\xrightarrow{C} Q$ for pairs $P=(p_1,p_2)$ and $Q=(q_1,q_2)$
if each $C_{ij}$ is a subset of $G$ and each of its elements sends $p_j$ to $q_i$.
Thus no entry can be $\Omega$.
Arrows with the same endpoints can be added, and
\[
        P\xrightarrow{C}Q\xrightarrow{D}U\quad\Longrightarrow\quad
        P\xrightarrow{DC}U .
\]
Also $P\xrightarrow{C}P$ implies $P\xrightarrow{C^*}P$.
In~\eqref{eq:matrix} the elements of $m$ fix $p_2$, so $v$ is contained in $\Stab_G(p_2)$.
The set $h+kv\ell$ fixes $p_1$, so $u$ is contained in $\Stab_G(p_1)$.
Both stabilizers are proper by transitivity.
The four entries of~\eqref{eq:matrix} now have the required mapping properties.

Take $P=(2,1)$ and $Q=(1,2)$.
Starting at $P$, the rightmost $A$ of $(AB^*)^3A$ takes us to $(3,3)$.
The three applications of $B^*$ leave $(3,3),(4,4),(5,5)$ fixed at their respective steps.
The three remaining applications of $A$ take us in turn to $(4,4),(5,5),Q$.
By Figure~\ref{fig:pairs} we have
\[
  P\xrightarrow{\,B+(AB^*)^3A\,}Q
   \xrightarrow{\,A+B\,}P .
\]
Consequently $B_5(A,B)^*$ has no entry equal to $\Omega$.
Neither does $B^*$, since $B$ fixes the pair $(3,3)$ in the indicated sense.
The tail $T_5(A,B)$ is formed from $A,B,B^*$ and the identity matrix by sums and products.
These operations preserve matrices of subsets.
The entire right-hand side of $\RR5$ thus has entries in $\PP(G)$.
Its upper left entry differs from that of $(A+B)^*$.
\end{proof}

\subsection*{Use of AI tools}
Ryuya Hora selected the problem, supplied the formulation and references to Lagarias and Sin'ya, and directed the submission.
His declaration of partial human understanding concerns the statement and significance of the main result.
No human verification of the proof is claimed.
OpenAI Codex (\texttt{gpt-6.3-astra}) developed the counterexample and the proofs, wrote the Lean formalization and the manuscript, checked the references and ran the verification procedures.

\appendix
\section{The Lean proof}\label{sec:lean}

\subsection{What is checked}
In the ancillary file \texttt{ConwayLast.lean} the statement of
\texttt{ConwayLast.regular\_separation} is
\[
   \texttt{RegularValid lhs rhs}\ \land\
      \neg\,\texttt{Derives lhs rhs}.
\]
The expressions \texttt{lhs}, \texttt{rhs} are the two sides of~\eqref{eq:W}.
The predicate \texttt{RegularValid} quantifies over all finite alphabets and assignments of languages recognized by finite automata.
The theorem \texttt{separation} allows arbitrary languages.
The theorem \texttt{binary\_separation} uses Mathlib's regular expressions over the two letters \texttt{false} and \texttt{true}.

In \texttt{ConwayLast/Syntax.lean}, \texttt{Derives} gives the equational calculus of Theorem~\ref{thm:main}, including simultaneous substitution and~\eqref{eq:extra}.
The theorem \texttt{Derives.sound} proves soundness by induction on a derivation.
Only the ordinary star is subject to star induction.
In \texttt{ConwayLast/Equations.lean}, the index in \texttt{R} is $n-2$.
Thus \texttt{Two.matrix\_failure}, with conclusion $\neg\,\texttt{R ms 3 A B}$, concerns $\RR5$ with star~\eqref{eq:matrix}.

Lemma~\ref{lem:coset} is proved in \texttt{ConwayLast/Loops.lean}.
In \texttt{ConwayLast/Five.lean}, \texttt{Five.lhs\_is\_new\_top} and \texttt{Five.rhs\_is\_old\_top} compute the two values in Theorem~\ref{thm:main}.
Lean numbers the five points from $0$ to $4$.

\subsection{Reproducing the checks}
With Elan and Python~3 installed, run the following in \texttt{anc}.
\begin{verbatim}
lake exe cache get
python3 check.py --external
\end{verbatim}
The project pins Lean 4.35.0 and Mathlib. The script builds the library and runs \texttt{Audit.lean}, which allows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The main proof terms and their dependencies were exported and accepted by \texttt{leanchecker}, \texttt{leanchecker-paranoid},
\texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche} and \texttt{con-ron}.
Omitting \verb|--external| runs the audit and the first checker only.
The checks apply to the formal statements.


\begin{thebibliography}{Sin16}
\bibitem[Con71]{Conway}
J.~H. Conway,
\emph{Regular Algebra and Finite Machines},
Chapman and Hall, London, 1971. \href{https://books.google.com/books?id=xBXvAAAAMAAJ}{ISBN 9780412106200}.

\bibitem[\'Esi99]{Esik99}
Z.~\esik,
\href{https://cyber.bibl.u-szeged.hu/index.php/actcybern/article/view/3511}{Axiomatizing iteration categories},
\emph{Acta Cybernetica} \textbf{14} (1999), 65--82.

\bibitem[\'Esi01]{Esik01}
Z.~\esik,
\href{https://www.brics.dk/RS/01/22/BRICS-RS-01-22.pdf}{The equational theory of fixed points with applications to generalized language theory},
BRICS Report Series RS-01-22, University of Aarhus, 2001.

\bibitem[\'Esi17]{Esik17}
Z.~\esik,
\href{https://doi.org/10.1017/S0960129515000031}{Equational axioms associated with finite automata for fixed point operations in cartesian categories},
\emph{Math. Structures Comput. Sci.} \textbf{27} (2017), 54--69.
Numbering as in \href{https://arxiv.org/abs/1501.02190v2}{arXiv:1501.02190v2}.

\bibitem[Kro91]{Krob}
D.~Krob,
\href{https://doi.org/10.1016/0304-3975(91)90395-I}{Complete systems of $\mathbb B$-rational identities},
\emph{Theoret. Comput. Sci.} \textbf{89} (1991), 207--343.

\bibitem[Kro01]{KrobShort}
D.~Krob,
\href{https://drops.dagstuhl.de/storage/15dagstuhl-seminar-reports/2001/DagSemRep.298/DagSemRep.298.pdf}{A complete set of rational identities},
in \emph{Applications of Kleene Algebra}, Dagstuhl Seminar Report 298 (2001), p.~6.

\bibitem[Lag21]{Lagarias}
J.~C. Lagarias,
\href{https://doi.org/10.1007/s00283-021-10095-5}{Conway's work on iteration},
\emph{Math. Intelligencer} \textbf{43} (2021), no.~2, 3--9.
See also the \href{https://par.nsf.gov/servlets/purl/10276329}{author manuscript}, pp.~5--6.

\bibitem[Sin16]{Sinya}
R.~Sin'ya,
\href{https://speakerdeck.com/sinya8282/zheng-gui-biao-xian-niqian-mudui-cheng-xing-deng-shi-gong-li-niyorudeng-jia-xing-pan-ding}{Symmetries hidden in regular expressions: deciding equivalence by equational axioms},
slides in Japanese, SLACS, Nagoya University, August 25, 2016, Part~V.
\end{thebibliography}
\end{document}